\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=30mm,top=28mm,bottom=28mm,headheight=14pt,headsep=9mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,tikz}
\usepackage{microtype}
\usetikzlibrary{calc,arrows.meta}
\definecolor{ink}{HTML}{162332}
\definecolor{petrol}{HTML}{145768}
\definecolor{slate}{HTML}{485D6D}
\definecolor{cool}{HTML}{21628A}
\definecolor{warm}{HTML}{AB462E}
\definecolor{mist}{HTML}{DAEBEE}
\definecolor{rulecol}{HTML}{B8C9CD}
\usepackage[colorlinks=true,linkcolor=petrol,citecolor=petrol,urlcolor=petrol,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Optimal packings of seven equilateral spherical triangles},
 pdfsubject={Conjecture 5.12 of Hass and Schlafly},pdfauthor={}}
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}[lemma]
\newtheorem*{prop}{Proposition}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\R}{\mathbb R}
\newcommand{\inn}{\operatorname{int}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\U}{\mathrm U}
\newcommand{\D}{\mathrm D}
\newcommand{\C}{\mathrm C}
\newcommand{\claim}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\partcase}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title[Seven equilateral spherical triangles]{Optimal packings of seven equilateral\\ spherical triangles}
\date{}
\begin{document}
\begin{abstract}
We prove that the largest common angle of seven congruent equilateral
triangles with pairwise disjoint interiors on the unit sphere is
\(90^\circ\). In every extremal packing, four triangles share a vertex
and tile a hemisphere. This proves both parts of Conjecture~5.12 of
Hass and Schlafly. The key step is to show that in any packing of seven spherical
octants there is a repeated vertex whose antipode is also a vertex.
Otherwise, selecting three octants and three antipodal images yields an embedding on the sphere
of \(K_{3,3}\). We then compare longitude intervals with equatorial
traces. We also classify the three octants in the other hemisphere
and show that their unique common point need not be a vertex of all three.
The deformation to the octahedral example gives path connectedness
modulo rotations and relabelling. We verify the Main Theorem,
classification, counterexample, timed \(\mathrm{SO}(3)\) paths, equality of the
final-stage relative rotations and path connectedness of the quotient in Lean~4, using
determinant signs and parity in place of the embedding argument.
\end{abstract}
\maketitle
\markboth{Seven equilateral spherical triangles}{Seven equilateral spherical triangles}

\section{Introduction}
A closed spherical triangle on the unit sphere \(\Sph\subset\R^3\)
is the intersection of the sphere with the cone of nonnegative linear
combinations of three linearly independent unit vectors. Its edges are
shorter great-circle arcs. We call the triangle equilateral if its
three edges have equal length. A packing is a family of such triangles
with pairwise disjoint interiors relative to the sphere. Boundary
contacts are allowed.

Following Hass and Schlafly~\cite{HS}, let \(\theta^*(7)\) be the
supremum of the common interior angle over packings of seven congruent
equilateral spherical triangles. Deleting one face from the spherical
octahedral tiling gives the lower bound \(90^\circ\). The spherical
excess formula gives only \(7(3\theta-\pi)\le4\pi\), or
\(\theta\le11\pi/21\) in radians. The following result settles
both assertions of \cite[Section~5.5, Conjecture~5.12]{HS}.
\begin{mainthm}
We have \(\theta^*(7)=90^\circ\). In every packing attaining this
value, four of the triangles have a common vertex \(p\) and tile the
closed hemisphere \(H_p=\{x\in\Sph:x\cdot p\ge0\}\).
The other three lie in \(H_{-p}\).
\end{mainthm}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.09]
\begin{scope}[shift={(-2.45,0)}]
  \foreach \t/\c in {0/mist,90/cool!26,180/mist,270/cool!26}{
    \fill[\c] (0,0)--(\t:1.2) arc[start angle=\t,delta angle=90,radius=1.2]--cycle;
    \draw[petrol,semithick](0,0)--(\t:1.2);}
  \draw[petrol,semithick] (0,0) circle(1.2);
  \fill[petrol] (0,0) circle(1.55pt) node[above right,inner sep=2pt] {\small \(p\)};
  \node[font=\small] at (0,-1.5){\(H_p\)};
\end{scope}
\begin{scope}[shift={(2.45,0)}]
  \foreach \t in {10,125,253}{
   \filldraw[fill=warm!13,draw=warm,semithick] (0,0)--(\t:1.2) arc[start angle=\t,delta angle=90,radius=1.2]--cycle;}
  \draw[slate,semithick] (0,0) circle(1.2);
  \fill[warm] (0,0) circle(1.55pt) node[above right,inner sep=2pt,yshift=4pt] {\small \(-p\)};
  \node[font=\small] at (0,-1.5){\(H_{-p}\)};
\end{scope}
\end{tikzpicture}
\caption{Axial views of the two hemispheres in an optimal packing.
The three gaps on the right may have unequal widths.}\label{fig:hem}
\end{figure}

The same incidence lemma drives both parts of the proof.
Section~\ref{sec:key} establishes it by a planar graph argument.
Section~\ref{sec:value} deduces a bound for obtuse trihedral angles and hence the optimal angle. Sections~\ref{sec:axis}--\ref{sec:tile}
use it to select a polar axis and find four coincident vertices.
Section~\ref{sec:other} describes the freedom left in the opposite hemisphere
and clarifies the comparison with an octahedron in the conjecture.
Section~\ref{sec:lean} describes the formal verification.

\section{Octants and antipodes}\label{sec:pole}
For an orthonormal basis \(e_1,e_2,e_3\), write
\[
 T(e_1,e_2,e_3)=\{x\in\Sph:x\cdot e_i\ge0\quad (1\le i\le3)\}.
\]
We call this triangle a \emph{spherical octant}, or simply an octant.
Its vertices are the \(e_i\), its edges have length \(\pi/2\),
and its angles are right angles. Write \(-T=\{-x:x\in T\}\).

A closed convex spherical polygon with nonempty interior is the closure
of its interior. Hence if two such polygons \(P,Q\) have disjoint interiors,
\begin{equation}\label{eq:closure}
 (\inn P)\cap Q=P\cap(\inn Q)=\varnothing.
\end{equation}
Indeed, any neighborhood of a point of \(Q\) contains an interior point
of \(Q\). The implication holds for any two sets that are the closures
of their interiors.

\begin{lemma}[Antipodal intersection]\label{lem:anti}
If octants \(T,T'\) have disjoint interiors, then \(T\cap(-T')\ne\varnothing\).
\end{lemma}
\begin{proof}
We first establish a finite separation principle. If vectors
\(v_1,\ldots,v_N\), \(N\ge1\), admit no relation
\(\sum_i\lambda_i v_i=0\) with all \(\lambda_i>0\), there is a unit
vector \(n\) with \(n\cdot v_i\ge0\) for every \(i\).

Among nonnegative relations, including the zero relation, choose one
with as many positive coefficients as possible. Let \(A\) be the set of
their indices and \(L\) the span of the corresponding vectors.
Every vector of \(L\) is a nonnegative combination of those vectors:
add a sufficiently large multiple of the chosen relation to any
linear representation in them. This also holds if \(A\) is empty.

Project the remaining vectors, of which there is at least one,
orthogonally onto \(L^\perp\). Their convex hull \(K\) omits the origin.
Otherwise a convex combination of the remaining vectors would lie in
\(L\). Expressing its negative as above and adding the original relation
would enlarge the positive support. Since \(K\) is a compact convex
polytope, it has a point \(w\) nearest the origin. For every \(y\in K\),
\(w\cdot(y-w)\ge0\), since otherwise
\[
 \norm{w+t(y-w)}^2=\norm w^2+2t\,w\cdot(y-w)+t^2\norm{y-w}^2
\]
would be smaller than \(\norm w^2\) for sufficiently small \(t>0\).
Thus \(n=w/\norm w\) is orthogonal to the vectors indexed by \(A\)
and has strictly positive inner product with every remaining vector.

Apply this principle to \(a_1,a_2,a_3,-b_1,-b_2,-b_3\), where the
\(a_i\) and \(b_j\) are the vertices of \(T\) and \(T'\), respectively.
A strictly positive relation would give
\(\sum_i\alpha_i a_i=\sum_j\beta_j b_j\) with all coefficients
positive. The direction of this nonzero vector would be interior to
both octants. Thus there is a unit \(n\) with \(n\cdot a_i\ge0\)
and \(n\cdot b_j\le0\), as required.
\end{proof}

\begin{lemma}[Hemisphere criterion]\label{lem:pole}
For each \(p\in\Sph\), an octant \(T\) lies in \(H_p\) if and only if
\(p\in T\).
\end{lemma}
\begin{proof}
Both conditions say that \(p\) has nonnegative inner product with every
vertex of \(T\).
\end{proof}

Four octants in a packing that share a vertex \(p\) tile \(H_p\).
Indeed, each extends from the pole to the equator along a right angle
of meridians. The four sectors have disjoint interiors and together
span a full turn.

\section{A vertex incidence lemma for seven octants}\label{sec:key}
Let \(T_1,\ldots,T_7\) be a packing of octants and put
\[
 \nu(x)=\#\{i:x\text{ is a vertex of }T_i\}.
\]
\begin{lemma}[Vertex incidence]\label{lem:key}
There is a point \(p\in\Sph\) with \(\nu(p)\ge2\) and \(\nu(-p)\ge1\).
\end{lemma}

\noindent\textit{Proof.}
Suppose, to the contrary, that for every \(x\in\Sph\),
\begin{equation}\label{eq:forbid}
 \nu(x)\ge2\quad\Longrightarrow\quad \nu(-x)=0.
\end{equation}
Color \(R_i=T_i\) red and \(B_i=-T_i\) blue. Octants of the same
color have disjoint interiors. Lemma~\ref{lem:anti} gives
\(R_i\cap B_j\ne\varnothing\) whenever \(i\ne j\).
We shall represent nine of these incidences by a graph on the sphere.

\subsection{Two kinds of overlap}
A red octant \(R\) and a blue octant \(B\) \emph{overlap} if their
interiors meet. Call an overlap \emph{ordinary} if a vertex of one
octant lies in the interior of the other, and \emph{special} otherwise.
We treat boundary contacts separately below.

\claim{Claim A}
In a special overlap, \(R\cap B\) meets all three edges of each octant.
If a vertex \(x\) of \(R\) is in the relative interior of an edge of \(B\),
then \(R\) is contained in \(B\) in some neighborhood of \(x\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1,font=\small,thick, line join=round]
  \fill[warm!12] (90:1.55)--(210:1.55)--(330:1.55)--cycle;
  \fill[cool!12] (270:1.55)--(30:1.55)--(150:1.55)--cycle;
  \begin{scope}
   \clip (90:1.55)--(210:1.55)--(330:1.55)--cycle;
   \fill[petrol!24] (270:1.55)--(30:1.55)--(150:1.55)--cycle;
  \end{scope}
  \draw[warm] (90:1.55)--(210:1.55)--(330:1.55)--cycle;
  \draw[cool] (270:1.55)--(30:1.55)--(150:1.55)--cycle;
  \foreach \t/\i in {90/1,210/2,330/3}{
   \node[warm,inner sep=0pt] at (\t:1.85){\(p_{\i}\)};
   \node[cool,inner sep=0pt] at (\t+180:1.85){\(q_{\i}\)};}
\end{tikzpicture}
\caption{A special overlap. For an orthonormal basis \(p_1,p_2,p_3\),
put \(q_i=\frac23(p_1+p_2+p_3)-p_i\). The \(q_i\) are also orthonormal.
Central projection onto the plane through the \(p_i\) gives two triangles
symmetric about their common centroid.}\label{fig:special}
\end{figure}

Write \(p_i,q_j\) for the vertices of \(R,B\), respectively.

\partcase{A common vertex}
Suppose \(p_1=q_1\). This point meets two edges of each octant.
Subtract from a common interior point its component along \(p_1\).
The remaining vector has strictly positive coordinates along the
other two vectors of each basis. Its direction lies on both opposite
edges. If there is also a vertex in the relative interior of an edge,
the next argument applies to that incidence.

\partcase{A vertex in the relative interior of an edge}
Suppose \(p_1\) is interior to the edge \(q_2q_3\). In the \(p_i\)
basis write \(q_1=(0,u,v)\). At least one of \(u,v\) is positive,
since there is a common interior point. Both \(p_1\cdot q_2\) and
\(p_1\cdot q_3\) are positive. The projections of \(q_2,q_3\) onto
the \(p_2p_3\)-plane point in opposite directions, since \(p_1\) is a
positive combination of \(q_2,q_3\).

If \(u,v\) had opposite signs, one of these two projections, both
perpendicular to \((u,v)\), would have two positive coordinates.
Then \(q_2\) or \(q_3\) would be interior to \(R\), a contradiction.
Thus \(u,v\ge0\), so \(q_1\) lies on \(p_2p_3\). The points \(p_1,q_1\)
together meet every edge of each octant. Moreover \(y\cdot q_1\ge0\)
on \(R\), and the other two inequalities defining \(B\) are strict
near \(p_1\). This proves the local containment assertion.

\partcase{Neither octant contains a vertex of the other}
Every row and column of the orthogonal matrix \(M=(p_i\cdot q_j)\)
has both signs. Indeed, a nonnegative row would put \(p_i\) in \(B\),
and a nonpositive row would preclude a common interior point.
The column argument is symmetric.

If an entry vanishes, say \(M_{11}=0\), the remaining entries of
the first row have opposite signs, as do those of the first column.
Orthogonality to the first column forces the last two entries of
each remaining column to have the same sign and to be nonzero.
They cannot both vanish, since the first row would then contain
an entry of absolute value one. As each column has both signs,
columns two and three now have opposite signs in every position,
contrary to orthogonality.

The unique minority signs of two rows cannot occur in the same
column, since then all three products of corresponding entries
would have the same sign. Permute the columns to put the minority
signs on the diagonal. If one row had a different majority sign from
the other two, its diagonal entry would belong to a column of constant
sign. Thus the only possibilities are
\[
 \begin{pmatrix}-&+&+\\+&-&+\\+&+&-\end{pmatrix}
 \quad\text{and}\quad
 \begin{pmatrix}+&-&-\\-&+&-\\-&-&+\end{pmatrix}.
\]
In the second case the coordinates \(z\) and \(Mz\) of a common
interior point in the two bases are positive, yet
\(0<(Mz)_i<M_{ii}z_i\le z_i\) for all \(i\), contradicting
\(\norm{Mz}=\norm z\).

In the first case set \(w=q_1-(q_1\cdot p_1)p_1\). Then
\[
 \begin{aligned}
 w\cdot p_1&=0,& w\cdot p_2,\ w\cdot p_3&>0,\\
 w\cdot q_1&=1-(q_1\cdot p_1)^2>0,&
 w\cdot q_j&=-(q_1\cdot p_1)(p_1\cdot q_j)>0\quad(j=2,3).
 \end{aligned}
\]
Thus the direction of \(w\) lies in the relative interior of \(p_2p_3\)
and in the interior of \(B\). Cycling the indices and interchanging
the colors proves Claim~A.

\subsection{Special overlaps form a matching}
\claim{Claim B}
Under \eqref{eq:forbid}, each octant belongs to at most one special overlap.

Suppose \(R\) overlaps two distinct blue octants \(B,B'\) specially.
The sets \(K=R\cap B\) and \(K'=R\cap B'\) have positive area,
have disjoint interiors and meet every edge of \(R\). Project from
the sphere's center onto the plane through the vertices of \(R\).
On \(R\) this sends short great-circle arcs to segments and sends
\(K,K'\) to convex polygons \(P,Q\).

Let their vertices be \(y_i,z_j\). A strictly positive relation among
the differences \(y_i-z_j\) would, after normalizing the coefficients,
give a point expressible as a strictly positive convex combination
of each set of vertices. Since both polygons have positive area,
such a point is interior to both. Applying the separation principle
of Lemma~\ref{lem:anti} in the plane gives a unit vector \(n\)
with \(\min_i n\cdot y_i\ge\max_j n\cdot z_j\). A line therefore
separates the polygons weakly.

If the line missed all vertices of the projected triangle, one edge
would lie strictly on one side and could not meet the polygon on the
other side. The line cannot contain a whole edge, since both polygons
have positive area. Thus the line contains exactly one vertex \(x\).
If the other two vertices lay strictly on the same side, the triangle
would meet the opposite closed half-plane only at \(x\), so one polygon
would have zero area. The other two vertices therefore lie strictly
on opposite sides. Each polygon can meet
one of the two edges incident to \(x\) only at \(x\), so both contain it.

Back on the sphere, the vertex \(x\) of \(R\) is not interior to
\(B\), by the definition of a special overlap. If \(x\) were in the relative interior of an
edge of \(B\), Claim~A would put all nearby points of \(R\) in \(B\).
Interior points of \(K'\) arbitrarily close to \(x\) would then
contradict \eqref{eq:closure} for \(B,B'\). Thus \(x\) is a vertex
of \(B\) and likewise of \(B'\). This gives \(\nu(-x)\ge2\) and
\(\nu(x)\ge1\), contrary to \eqref{eq:forbid}. Interchange the colors
to finish the proof of Claim~B.

\subsection{Selecting six octants and trimming ordinary overlaps}
Taking antipodes interchanges the colors, so \(R_i,B_j\) overlap
specially if and only if \(R_j,B_i\) do. Since \(R_i\cap B_i=\varnothing\),
Claim~B gives a matching on the seven indices. Extend it arbitrarily
to three pairs and relabel them \((1,2),(3,4),(5,6)\), leaving \(7\)
unmatched. Retain just
\[
 R_1,R_2,R_7\qquad\text{and}\qquad B_3,B_4,B_5.
\]
The index sets are disjoint and no matched pair runs between them.
Thus all nine red--blue pairs meet and none overlaps specially.
In the rest of the proof we consider only these six octants.

Suppose a vertex \(a\) of \(R\) lies in \(\inn B\). Then \(a\cdot v>0\)
for every \(v\in B\), so the opposite edge of \(R\) misses \(B\).
The two edges from \(a\) leave \(B\) at points \(X,Y\), respectively.
By convexity their initial arcs, up to but excluding the exit points,
lie in \(\inn B\). Thus \(\partial R\cap\partial B=\{X,Y\}\).

Project the intersection onto the plane of the vertices of \(R\).
The vertices of the resulting polygon can only be \(X,Y\) and
vertices of either octant strictly inside the other. No two orthogonal
vectors can both lie inside an octant, since two interior points have
positive inner product. If \(B\) has no vertex in \(\inn R\), the
polygon is \(aXY\). Otherwise the two edges from its interior vertex
\(b\) also exit \(R\) at \(X,Y\). The polygon is \(aXbY\), with
\(a,b\) on opposite sides of the diagonal \(XY\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.96,line join=round,font=\small]
 \begin{scope}[shift={(-3.48,0)}]
 \coordinate (a) at (0,1.1);
 \coordinate (x) at (-.825,0); \coordinate (y) at (.825,0);
 \filldraw[fill=warm!11,draw=warm,thick] (-1.8,-1.3)--(a)--(1.8,-1.3)--cycle;
 \filldraw[fill=cool!10,draw=cool,thick] (-2,0)--(0,2.15)--(2,0)--cycle;
 \filldraw[draw=warm,fill=warm!20!mist,thick] (x)--(a)--(y);
 \draw[petrol,line width=1.25pt](x)--(y);
 \foreach \v/\pos/\m in {a/above/a,x/above left/X,y/above right/Y}{
   \fill[ink] (\v) circle (1.4pt) node[\pos,inner sep=2pt] {\(\m\)};}
 \node[warm] at (0,-.85){\(R\)};\node[cool] at (.86,.83){\(B\)};
 \end{scope}
 \begin{scope}[shift={(3.48,.4)}]
 \coordinate (a) at (0,.8); \coordinate (b) at (0,-.8);
 \coordinate (x) at (-.64,0); \coordinate (y) at (.64,0);
 \filldraw[fill=warm!11,draw=warm,thick] (-2,-1.7)--(a)--(2,-1.7)--cycle;
 \filldraw[fill=cool!10,draw=cool,thick] (-2,1.7)--(b)--(2,1.7)--cycle;
 \fill[fill=warm!20!mist](x)--(a)--(y)--(b)--cycle;
 \draw[warm,thick](x)--(a)--(y);
 \draw[cool,thick](x)--(b)--(y);
 \draw[petrol,line width=1.25pt](x)--(y);
 \foreach \v/\pos/\m in {a/above/a,b/below/b,x/left/X,y/right/Y}{
   \fill[ink] (\v) circle(1.4pt) node[\pos,inner sep=2pt] {\(\m\)};}
 \node[warm] at (1,-1.28){\(R\)};\node[cool] at (1,1.28){\(B\)};
 \end{scope}
\end{tikzpicture}
\caption{Ordinary overlaps, schematically. Cut off one corner on the
left and two on the right. In both cases retain the common chord \(XY\).}
\end{figure}

Cut off the corner of \(R\) containing \(a\) along the short arc
\(\widehat{XY}\), retaining the arc. If \(b\) exists, cut \(B\) in the
same way. The two remaining polygons meet precisely along the arc.

These cuts can all be made simultaneously. The arcs from \(a\) to
points of \(\widehat{XY}\) sweep out the corner and, except for their
last points, lie in \(\inn B\). By \eqref{eq:closure}, no deleted point
belongs to another blue octant. The analogous statement holds for blue
corners. Hence cuts preserve all other red--blue incidences.

Each vertex is cut at most once. On any original edge, the two
possibly deleted end intervals are disjoint and their exit points
are retained, even if the two exits coincide. Thus a relative interior
point survives on each edge. After projection these three points are
noncollinear, so the remaining convex polygon has positive area.

The six resulting closed convex polygons have pairwise disjoint interiors.

\subsection{Contacts at a single point}
An ordinary overlap now gives a common arc. A boundary contact
of the original octants is an arc or a single point by convexity,
and the cuts preserve the entire contact.

\claim{Claim C}
For each \(x\), at most one of the nine original red--blue pairs
has intersection exactly \(\{x\}\).

Consider such a contact. By \eqref{eq:closure}, every octant containing
\(x\) has \(x\) on its boundary. Project a neighborhood of \(x\) by
\(y\mapsto y/(x\cdot y)\) onto the tangent plane \(x\cdot z=1\).
Edges through \(x\) become straight segments. Locally each octant
occupies a right angle at a vertex or a closed half-plane at an
interior point of an edge. We compare the closed intervals of directions
of these sectors. A single-point contact admits no common direction,
since a shared ray gives a short common arc. In particular, two
half-planes cannot meet only at \(x\).

\partcase{Only one color has a vertex at \(x\)}
Suppose it is red. At most two blue half-planes occur. Each makes
single-point contact with at most one red right angle, since two
interior-disjoint right angles cannot both fit strictly inside an
open semicircle of directions.

If two contacts occur, the blue half-planes are complementary.
Each red right angle in a contact lies strictly inside the other blue
half-plane in direction space. Write \(x,u,v\) for its octant's
vertices and \(q\) for the vertex opposite the blue edge defining
this other half-plane. Then
\[
 q\cdot x=0,\qquad q\cdot u>0,\qquad q\cdot v>0.
\]
Thus \(q\) lies in the relative interior of the red edge \(uv\).
Since \(u,v\) are perpendicular to the point \(x\) of the blue octant,
neither lies inside it. The two remaining blue vertices are perpendicular
to the red point \(q\) and cannot lie inside the red octant.
The two octants have common interior points near \(x\), so this
overlap is special, contrary to our selection.

\partcase{Both colors have vertices at \(x\)}
By \eqref{eq:forbid}, exactly one octant of each color has a vertex
there, say \(R,B\). At most one further octant of each color has an
edge through \(x\), say \(R',B'\). The only possible single-point
contacts are
\[
 (R,B),\qquad (R,B'),\qquad (R',B).
\]
In fact neither of the last two can occur. If \(R,B'\) meet only
at \(x\), the directions of \(R\) lie strictly in the
semicircle complementary to \(B'\), and those of \(B\) lie in that
closed semicircle. Two intervals of length \(90^\circ\) in an interval
of length \(180^\circ\), one missing both endpoints, overlap in positive
length. Hence \(R,B\) overlap. The overlap is special because their
other vertices are perpendicular to their common vertex. This contradicts the selection. Interchanging colors excludes
\(R',B\), leaving only \(R,B\). This proves Claim~C.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.92,thick,font=\small]
\foreach \x in {0,3,6}{
 \draw[slate,dashed] (\x,1.45)--++(1.05,0);
}
\foreach \x/\i in {0/1,1.05/2,3/3,4.05/4,6/5,7.05/6,9/7}{
 \node[draw=slate,circle,fill=white,inner sep=3pt] at (\x,1.45) {\(\i\)};
}
\foreach \x/\i in {0/1,1.05/2,9/7}{
 \draw[warm,->] (\x,1.04)--(\x,.45);
 \node[warm] at (\x,.13) {\(R_{\i}\)};
}
\foreach \x/\i in {3/3,4.05/4,6/5}{
 \draw[cool,->] (\x,1.04)--(\x,.45);
 \node[cool] at (\x,.13) {\(B_{\i}\)};
}
\end{tikzpicture}
\caption{Dashed lines indicate the extended matching. Choose one pair
and the unmatched index for red, and three indices from the other two
pairs for blue. Index \(6\) is unused.}
\end{figure}

\subsection{Nine connection points}
Choose a point in each red--blue intersection. First take all singleton
contacts, which are distinct by Claim~C. For the remaining pairs choose
points successively in the relative interiors of their common arcs,
avoiding all earlier choices. This gives nine distinct points.

Choose an interior center in each polygon and join it to its three
connection points by short great-circle arcs. The endpoints of each
arc lie in one octant, with the center interior to it, so their inner
product is positive. The arc is unique and shorter than \(\pi/2\).
Except for its connection point it lies in the interior of the polygon.

Each polygon is the closure of its interior. Hence no interior point
of one belongs to another, and the connection points lie on the two
respective boundaries. Arcs in different polygons can meet only at
their shared connection point. If two arcs from one center met again,
their lengths would force them to leave in the same direction. The
nearer connection point would then be interior to the polygon,
a contradiction.

Joining the two arcs at each connection point gives a spherical
embedding of \(K_{3,3}\). This simple connected bipartite graph has no
bridges, since every edge lies on a four-cycle. Each face therefore
has boundary length at least four. Euler's formula gives
\[
 4F\le 2E,\qquad V-E+F=2,\qquad E\le 2V-4.
\]
But \(V=6\) and \(E=9>8\). This proves Lemma~\ref{lem:key}.
\hfill\qedsymbol

If the seven closed octants were pairwise disjoint even on their
boundaries, no point could belong to two octants of the same color.
The incidence lemma also allows contacts along edges or at vertices,
as needed for the equality case. Claim~C ensures that even then no
two edges are forced to use the same connection point.

\section{The optimal angle}\label{sec:value}
Let \(a,b,c\) be the vertices of an equilateral spherical triangle
of side length \(s\). Put \(q=a\cdot b=b\cdot c=c\cdot a=\cos s\).
Linear independence implies \(a+b+c\ne0\), so
\(\norm{a+b+c}^2=3+6q>0\). Since the vertices are distinct,
\(-1/2<q<1\). Intersecting the great-circle planes at \(a\) with
the tangent plane gives edge directions \(b-qa,c-qa\). Thus the
common angle \(\theta\) satisfies
\begin{equation}\label{eq:angle}
 \cos\theta=\frac{(b-qa)\cdot(c-qa)}{\norm{b-qa}\,\norm{c-qa}}
 =\frac{q-q^2}{1-q^2}=\frac{q}{1+q}.
\end{equation}
In particular \(\theta>90^\circ\) precisely when \(q<0\), and
\(\theta=90^\circ\) precisely for octants.

\claim{An inscribed closed octant}
Suppose more generally that \(a,b,c\) are independent unit vectors
with pairwise negative inner products. Write \([v]=v/\norm v\) for
\(v\ne0\). Choose \(\varepsilon>0\) so small that
\(x=[a+\varepsilon(b+c)]\) satisfies \(x\cdot b<0\) and \(x\cdot c<0\).
Put
\[
 y=[b-(b\cdot x)x],\qquad z=[c-(c\cdot x)x-(c\cdot y)y].
\]
Here \(c\cdot y<0\) because \(c\cdot b-(b\cdot x)(c\cdot x)<0\).
Consequently each vector before normalization is a strictly positive
combination of \(a,b,c\) and is nonzero. The resulting vectors are
orthonormal. Every point of the closed octant \(T(x,y,z)\) is a
strictly positive combination of \(a,b,c\), hence interior to the
original triangle.

\claim{Corollary on obtuse trihedral angles}
At most six convex trihedral angles with a common apex and pairwise
disjoint interiors can have all their face angles obtuse. Indeed,
on intersecting with the unit sphere centered at the apex, each
triple of unit edge directions has pairwise negative inner products.
The construction above puts a closed octant inside each triangle.
Seven such octants would be disjoint even on their boundaries,
contrary to Lemma~\ref{lem:key}.

The bound for trihedral angles uses only the case of disjoint closed
octants. To classify equality we need Lemma~\ref{lem:key} even when
boundaries meet, including contacts at a single point.

By \eqref{eq:angle} the corollary bounds the common angle by \(90^\circ\).
Any seven coordinate octants attain this bound, proving the first
assertion of the Main Theorem.

\section{A polar axis and longitude intervals}\label{sec:axis}
By \eqref{eq:angle} it remains to study seven octants. Use the
antipodal points of Lemma~\ref{lem:key} as poles \(p,-p\), interchanging
them if necessary so that \(a=\nu(p)\ge b=\nu(-p)\).
At most four right angles fit at a pole. If \(a=4\), we already have
the desired tiling by Section~\ref{sec:pole}. Otherwise
\begin{equation}\label{eq:ab}
 2\le a\le3,\qquad 1\le b\le a.
\end{equation}

\subsection{The nonpolar octants}
Call an octant with vertex \(p\) or \(-p\) a north or south polar
octant, respectively. Neither pole can be interior to any octant,
by \eqref{eq:closure}. Hence the vertices of an octant cannot all
lie strictly north of the equator or all strictly south, since that
would place the corresponding pole in its interior. Two equatorial
vertices force the third to be a pole. This leaves three types:
\[
\begin{array}{c l c}
\text{Type}&\text{Locations of the vertices}&\text{Count}\\ \hline
\U&\text{Two north, one south or on the equator}&u\\
\D&\text{Two south, one north or on the equator}&d\\
\C&\text{One north, one south, one on the equator}&c
\end{array}
\]
Here north and south refer to the open hemispheres. Thus
\begin{equation}\label{eq:total} a+b+u+d+c=7.\end{equation}
Measure longitude in quarter turns, modulo \(4\). On a common arc of
length less than \(4\), lift longitudes to a real interval along that
arc. Each polar octant occupies a unit interval whose ends are its
equatorial vertices.

\subsection{Longitude range and equatorial trace}
For a nonpolar octant \(T\) let \(J\) be the set of longitudes of
its points other than the poles, and let \(I\) be the longitudes of
its equatorial trace, possibly a singleton. Write
\(v_h=v-(v\cdot p)p\). We identify a longitude with the corresponding
horizontal unit vector when convenient.

\begin{lemma}[Longitude intervals]\label{lem:int}
For types \(\U,\D\) the trace is an interval \(I=[l,r]\) and
\begin{equation}\label{eq:int}
 0\le r-l<1,\qquad J=[r-1,l+1].
\end{equation}
For type \(\U\), the strictly northern nonpolar points realize all
of \(J\), and every strictly southern point has longitude in \((l,r)\).
For type \(\D\) interchange north and south. For type \(\C\),
\(I=J\) has length \(1\).
\end{lemma}
\begin{proof}
For type \(\U\) denote the northern vertices by \(x,y\) and the third
by \(z\). We have \(x_h\cdot y_h=-(x\cdot p)(y\cdot p)<0\).
Expanding \(p\) in this basis and projecting gives
\begin{equation}\label{eq:pro}
 -(p\cdot z)z_h=(p\cdot x)x_h+(p\cdot y)y_h.
\end{equation}
If \(z\) is strictly south, \(x_h,y_h\) are not collinear, for
otherwise \eqref{eq:pro} would place all three vertices in a plane
through the origin. Their shorter direction interval \([L,R]\) has
\(1<R-L<2\) and contains the direction of \(z_h\) in its interior.
Every nonnegative combination with nonzero horizontal projection has
direction in this interval. The edge \(xy\) lies strictly north and
realizes the whole interval, so \(J=[L,R]\).

An equatorial unit vector belongs to \(T\) precisely when its inner
products with \(x_h,y_h,z_h\) are nonnegative, equivalently when it
is within one quarter turn of every direction in \([L,R]\). Thus
\(I=[R-1,L+1]\), giving \eqref{eq:int}. For a strictly southern
\(w\in T\),
\[
 w_h\cdot x_h=w\cdot x-(w\cdot p)(x\cdot p)>0,\qquad w_h\cdot y_h>0.
\]
Its longitude is therefore strictly between \(R-1\) and \(L+1\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.1cm,y=.88cm,font=\small,thick]
 \foreach \y in {0,1}{\draw[rulecol] (-.16,\y)--(2.06,\y);}
 \foreach \x in {.2,.62,1.2,1.62}{\draw[rulecol,dashed,thin] (\x,-.10)--(\x,1.10);}
 \draw[cool,very thick] (.2,1)--(1.62,1);
 \draw[warm,very thick] (.62,0)--(1.2,0);
 \foreach \x/\t in {.2/L,1.62/R}{\fill[cool](\x,1)circle(1.8pt)node[above]{\(\t\)};}
 \fill[warm](.62,0)circle(1.8pt)node[below]{\(l=R-1\)};
 \fill[warm](1.2,0)circle(1.8pt)node[below]{\(r=L+1\)};
 \node[cool,left] at (-.16,1){\(J\)};\node[warm,left] at (-.16,0){\(I\)};
 \draw[slate,thin,<->] (.2,.66)--(1.2,.66) node[midway,fill=white,inner sep=1.5pt]{\(1\)};
 \draw[slate,thin,<->] (.62,.32)--(1.62,.32) node[midway,fill=white,inner sep=1.5pt]{\(1\)};
\end{tikzpicture}
\caption{The nondegenerate trace \(I\) and range \(J\).
The arrows give \(r-L=R-l=1\).}
\end{figure}

If \(z\) is equatorial, the edge \(xy\) passes through \(p\) and
realizes only two longitudes away from \(p\). Now \(x_h,y_h\) point
in opposite directions perpendicular to \(z\). The vertex inequalities
give \(I=\{z\}\), and the octant lies in \(H_p\). Every horizontal
unit direction \(h\) realized by the octant satisfies \(h\cdot z\ge0\).
Conversely, given such an \(h\), for sufficiently small \(\varepsilon>0\),
\[
 (p+\varepsilon h)\cdot x>0,\quad
 (p+\varepsilon h)\cdot y>0,\quad
 (p+\varepsilon h)\cdot z=\varepsilon h\cdot z\ge0.
\]
The direction of \(p+\varepsilon h\) is strictly north in \(T\) with
longitude \(h\). Hence \(J\) is the closed semicircle centered at \(z\)
and \eqref{eq:int} still holds. Reflection gives the result for type \(\D\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,>=Stealth,font=\small]
  \fill[cool!10](0,0)--(1.64,0) arc[start angle=0,end angle=180,radius=1.64]--cycle;
  \draw[cool,very thick](1.64,0) arc[start angle=0,end angle=180,radius=1.64];
  \draw[slate,->] (0,0)--(1.45,0)node[below]{\(x_h\)};
  \draw[slate,->] (0,0)--(-1.45,0)node[below]{\(y_h\)};
  \draw[petrol,->] (0,0)--(36:1.64) node[above right]{\(h\)};
  \draw[slate,dashed] (0,0)--(0,1.64);
  \fill[ink](0,0)circle(1.5pt) node[below]{\(O\)};
  \fill[warm](0,1.64)circle(2.1pt) node[above]{\(z\)};
  \node[cool] at (137:1.98){\(J\)};
\end{tikzpicture}
\caption{The singleton trace. The edge \(xy\) projects onto a segment
through the origin. The semicircle records horizontal directions,
of which only \(z\) is an equatorial point of the octant.}
\end{figure}

For type \(\C\) let \(z\) be the equatorial vertex and \(x,y\) the
other two. Both \(x_h,y_h\) are perpendicular to \(z\), and
\(x_h\cdot y_h=-(x\cdot p)(y\cdot p)>0\), so they share a direction
\(m\). The edge \(xy\) meets the equator at \(m\) in its relative
interior. Hence \(I=J\) is the unit arc from \(z\) to \(m\).
A short meridional step from \(m\) in either direction stays on \(xy\).
\end{proof}

Every interior point of a positive-length trace is interior to its
octant. For types \(\U,\D\) all three inner products are positive,
and for type \(\C\) the point \(m\) is a positive combination of
\(x,y\). Thus trace interiors are disjoint and avoid polar equatorial
edges. By \eqref{eq:closure} and Lemma~\ref{lem:int}, a type \(\U\)
range \(J\) avoids the interiors of the north polar intervals. The
south analogue holds for \(\D\), and both restrictions hold for \(\C\).

\section{Bounds on the numbers of octants}\label{sec:bounds}
\begin{lemma}[A common semicircle]\label{lem:semi}
If the ranges of two type \(\U\) octants lie in one closed semicircle,
their interiors intersect. If a type \(\U\) and a type \(\C\) octant
with disjoint interiors have ranges in one closed semicircle,
its midpoint must be the equatorial vertex of the type \(\C\) octant.
The same statements hold with \(\D\) in place of \(\U\).
\end{lemma}
\begin{proof}
Let \(m\) be the equatorial unit vector at the midpoint. Both octants
lie in \(H_m\), so both contain \(m\) by Lemma~\ref{lem:pole}.
For type \(\U\), retain the notation of Lemma~\ref{lem:int}.
We have \(m\cdot z>0\), since otherwise \(m\) would be a nonnegative
combination of the two northern vertices and could not be equatorial.
Thus \(m+\varepsilon p\) has strictly positive inner products with
all three vertices for sufficiently small \(\varepsilon>0\).
A short meridional step north from \(m\) enters the interior.

For two type \(\U\) octants this gives a common interior point.
If the other octant has type \(\C\) and \(m\) is not its equatorial
vertex, then \(m\) is interior to it or interior to the edge joining
its northern and southern vertices. A short step north stays in it,
contradicting \eqref{eq:closure}. The southern argument is identical.
\end{proof}

It follows that
\begin{equation}\label{eq:counts}
\begin{aligned}
 a=2&\ \Longrightarrow\ u\le1,& a=3&\ \Longrightarrow\ u=0,\\
 b=2&\ \Longrightarrow\ d\le1,& b=3&\ \Longrightarrow\ d=0.
\end{aligned}
\end{equation}
Indeed, when \(a=2\), the north polar intervals leave gaps of total
length \(2\). Each type \(\U\) range has length greater than \(1\),
so two such ranges would have to lie in the same gap, contrary to
Lemma~\ref{lem:semi}. For \(a=3\) the total gap length is only \(1\).
The southern bounds follow likewise. Since each type \(\C\) trace
has length \(1\), we also have
\begin{equation}\label{eq:cc} a+c\le4,\qquad b+c\le4.\end{equation}

\begin{corollary}\label{cor:adj}
If \(a=2,\ u\ge1,\ c\ge1\), the north polar intervals are adjacent.
The midpoint \(m\) of the remaining semicircle is the equatorial vertex
of every type \(\C\) octant, and both north polar octants have vertex
\(-m\). The analogous assertion holds in the south.
\end{corollary}
\begin{proof}
A type \(\U\) range and a type \(\C\) range cannot occupy different
gaps, since their lengths sum to more than \(2\). If the common gap
had length less than \(2\), two closed semicircles with different
midpoints could each cover it. Lemma~\ref{lem:semi} would make both
midpoints the unique equatorial vertex of the same type \(\C\) octant.
Thus the gap is a semicircle containing all type \(\C\) ranges.
The two north polar intervals bisect the complementary semicircle at
\(-m\).
\end{proof}

Write \(u_0,d_0\) for the numbers of singleton traces of types
\(\U,\D\), respectively. In the singleton case of type \(\U\),
\(p\) lies in the relative interior of an edge, accounting for two
right angles at \(p\). A positive-length trace of this type requires
a strictly southern vertex, so the octant does not contain \(p\).
Counting at both poles gives
\begin{equation}\label{eq:poles} a+2u_0\le4,\qquad b+2d_0\le4.\end{equation}

\subsection{Strict separation of trace endpoints}
\begin{lemma}\label{lem:strict}
Suppose two type \(\D\) octants \(D_1,D_2\) have disjoint interiors
and their ranges lie in a common interval of length \(3\).
Writing their traces in that interval as \(I_i=[l_i,r_i]\), we have
\begin{equation}\label{eq:strict}
 \max\{|l_1-l_2|,|r_1-r_2|\}>1.
\end{equation}
\end{lemma}
\begin{proof}
Translate the interval to \([0,3]\). By Lemma~\ref{lem:anti}, choose
\(v\in D_1\) with \(-v\in D_2\). Neither octant contains the north
pole, so neither point is a pole. Interchanging indices if necessary,
take \(v\) in the closed northern hemisphere. With \(\alpha,\beta\)
the respective longitudes of \(v,-v\) in \([0,3]\), Lemma~\ref{lem:int}
gives
\[
 |\beta-\alpha|=2,\qquad \alpha\in[l_1,r_1],\qquad
 \beta\in[r_2-1,l_2+1].
\]
At least one of the last two inclusions is strict at both ends.
If \(v\) is strictly north, its horizontal projection has positive
inner product with the horizontal projections of both southern
vertices of \(D_1\), so \(l_1<\alpha<r_1\).
If \(v\) is equatorial, so is \(-v\). Since \(r_2-l_2<1\),
\[
 r_2-1<l_2\le\beta\le r_2<l_2+1,
\]
even when \(l_2=r_2\). In either case
\begin{equation}\label{eq:double}
 r_2-1-r_1<\beta-\alpha<l_2+1-l_1.
\end{equation}
The value \(2\) gives \(l_2-l_1>1\), and the value \(-2\) gives
\(r_1-r_2>1\). This proves \eqref{eq:strict}.
\end{proof}

\subsection{A single south polar octant}
\begin{lemma}\label{lem:south}
In the packing of seven octants, if \(a\ge2\) and \(b=1\), then \(d\le2\).
\end{lemma}
\begin{proof}
Place the south polar interval at \([3,4]\). Every type \(\D\)
range lies in \([0,3]\). By \eqref{eq:int}, its trace satisfies
\begin{equation}\label{eq:lr}
 0\le l\le2,\qquad 1\le r\le3,\qquad 0\le r-l<1.
\end{equation}
No two traces can be nested, since then both endpoint distances
would be less than \(1\), violating Lemma~\ref{lem:strict}.
Thus we can order both endpoint sequences strictly increasingly
at once. At every step at least one sequence increases by more
than \(1\). Each can do so at most once by \eqref{eq:lr}, so \(d\le3\).

Suppose \(d=3\). Each sequence must have one such increase.
If \(r_2-r_1>1\) and \(l_3-l_2>1\), then \(r_2>2\) and \(l_2<1\),
contradicting \(r_2-l_2<1\). Hence
\begin{equation}\label{eq:jumps} l_2-l_1>1,\qquad r_3-r_2>1.\end{equation}
It follows that \(l_1<1,\ l_2>1,\ r_2<2,\ r_3>2\) and
\[
 r_3-l_1=(r_3-r_2)+(r_2-l_2)+(l_2-l_1)>2.
\]
The first and third traces have positive length. The north polar
intervals must avoid their interiors, leaving only
\[
 [r_1,l_3]\quad\text{of length at most }1,\qquad
 [r_3,4+l_1]\quad\text{of length less than }2.
\]
Each gap accommodates at most one north polar interval. Since
\(a\ge2\), we have \(a=2\) and the first gap has length \(1\).
Thus \(r_1=1,\ l_3=2\), and the north polar intervals are
\begin{equation}\label{eq:remain}
 [1,2],\qquad [w,w+1],\qquad r_3\le w\le3+l_1.
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.12cm,y=1.04cm,font=\small,line cap=round]
 \foreach \t in {1,2,3.07,4.07,5}{\draw[dashed,rulecol,thin](\t,-.5)--(\t,1.15);}
 \foreach \t in {0,1}{\draw[rulecol,thin](0,\t)--(5.17,\t);}
 \foreach \l/\r/\n in {.25/1/I_1,2/2.75/I_3,4.25/5/I_1+4}{
   \draw[warm,line width=2.1pt](\l,1)--(\r,1)node[midway,above=3pt]{\(\n\)};
   \fill[warm](\l,1)circle(1.75pt);\fill[warm](\r,1)circle(1.75pt);}
 \fill[warm](1.5,1)circle(1.9pt)node[above=3pt]{\(I_2\)};
 \foreach \t/\n in {.25/l_1,1/1,2/2,2.75/r_3,4.25/4+l_1,5/5}{
   \node[below,inner sep=2pt] at (\t,1){\(\n\)};}
 \foreach \l/\r in {1/2,3.07/4.07}{
   \draw[cool,line width=2.1pt](\l,0)--(\r,0);
   \fill[cool](\l,0)circle(1.75pt);\fill[cool](\r,0)circle(1.75pt);}
 \foreach \t/\n in {1/1,2/2,3.07/w,4.07/w+1,5/5}{
   \node[below,inner sep=2pt] at (\t,0){\(\n\)};}
 \draw[petrol,thin,<->](2,-.52)--(3.07,-.52);
 \draw[petrol,thin,<->](4.07,-.52)--(5,-.52);
 \node[warm,left] at (0,1){Traces};
 \node[cool,left] at (0,0){North};
\end{tikzpicture}
\caption{Necessary positions if \(d=3\). The middle trace is shown
as a singleton. Arrows indicate the gaps between north polar intervals.}
\end{figure}

Any range \(J\) of type \(\U\) or \(\C\) must fit in \([2,w]\)
or \([w+1,5]\). Since \(2<r_3\le w\le3+l_1<4\), both gaps have
length less than \(2\). Hence the trace \(I=[l,r]\) has positive
length, and \(J=[r-1,l+1]\) holds for both types, including
\(r-l=1\) for type \(\C\).

If \(J\subseteq[2,w]\), then
\[
 2\le l\le w-1\le2+l_1<r_3,
\]
so the interiors of \(I\) and the third trace \([2,r_3]\) intersect.
If \(J\subseteq[w+1,5]\), then
\[
 4+l_1<r_3+2\le w+2\le r\le5,
\]
so the interiors of \(I\) and the translated first trace
\([4+l_1,5]\) intersect. Both are impossible. Hence \(u=c=0\),
giving only \(a+b+d=2+1+3=6\) octants, contrary to \eqref{eq:total}.
\end{proof}

\section{Four octants tile a hemisphere}\label{sec:tile}
By \eqref{eq:ab}, \eqref{eq:counts} and Lemma~\ref{lem:south},
\(a+u\le3\) and \(b+d\le3\). Together with \eqref{eq:total} and
\eqref{eq:cc}, these inequalities yield \(1\le c\le2\).
We identify equatorial points with their longitudes.

\subsection{One octant of type C}
Now \(a+u=b+d=3\). Denote the unique type \(\C\) octant by \(C\).

\partcase{Case 1: \(a=3\)}
The three north polar intervals and the trace of \(C\) cover the
equator. Take the latter to be \([0,1]\) and the former to be
\([1,2],[2,3],[3,4]\). Every type \(\D\) trace is a singleton,
so \(d_0=d=3-b\). By \eqref{eq:poles}, \(b+2(3-b)\le4\), hence
\(b\ge2\).

If \(b=3\), the south polar intervals must occupy the same three
unit intervals. Four octants have vertex \(2\). If \(b=2\), then
\(d=1\). By the southern version of Corollary~\ref{cor:adj},
the south polar octants share vertex \(-m\), where \(m\) is the
equatorial vertex of \(C\). Its longitude is \(0\) or \(1\), so
\(-m\) has longitude \(2\) or \(3\). Either is shared by two
north polar octants.

\partcase{Case 2: \(a=b=2\)}
Here \(u=d=1\). Apply Corollary~\ref{cor:adj} on both sides.
Both applications give the same equatorial vertex \(m\) of \(C\),
so all four polar octants have vertex \(-m\).

\partcase{Case 3: \(a=2,\ b=1\)}
Here \(u=1,\ d=2\). By Corollary~\ref{cor:adj}, we may take the
equatorial vertex of \(C\) to be \(0\) and, reversing orientation
if necessary, its range to be \([0,1]\). The two north polar
intervals are \([1,2],[2,3]\).

Any positive-length type \(\D\) trace must lie in \([-1,0]\).
If both have positive length, both ranges lie in \([-2,1]\) and
the two left endpoints and the two right endpoints of the traces
each differ by at most \(1\), contradicting Lemma~\ref{lem:strict}.
Two singletons violate \eqref{eq:poles}. Thus the traces are
\[
 [l,r]\subseteq[-1,0],\quad l<r,\qquad \{t\}.
\]
Lift the gap left by the south polar interval to \([k,k+3]\)
containing \([0,1]\). The range \([r-1,l+1]\) also contains \(0\),
so it has this same representation in the lift, since the gap
is shorter than a full turn. Choose the lift of \(t\) for which
\([t-1,t+1]\subseteq[k,k+3]\). We obtain
\[
 -2\le k\le r-1\le-1,\qquad k+1\le t\le k+2,\qquad -1\le t\le1.
\]
Lemma~\ref{lem:strict} gives \(\max\{|t-l|,|t-r|\}>1\). Only
\(t-l>1\) is possible, so \(0<t\le1\). If \(t<1\), this point
is interior to \(C\). If \(t=1\), it is interior to an edge of \(C\).
A short meridional step south stays on that edge but enters the
interior of the singleton-trace octant by the argument of
Lemma~\ref{lem:semi}. Both alternatives violate \eqref{eq:closure}.

\subsection{Two octants of type C}
Equations \eqref{eq:ab} and \eqref{eq:cc} give \(a=2\). The two
north polar intervals and the two type \(\C\) traces tile the
equator. Hence \(u=u_0,\ d=d_0\), and \eqref{eq:poles} and
\eqref{eq:total} give
\[
 u\le1,\qquad d\le1,\qquad b+u+d=3.
\]

\partcase{Case 1: \(b=2\)}
Here \(u+d=1\). Apply Corollary~\ref{cor:adj} on the side with a
type \(\U\) or \(\D\) octant. Its two polar intervals are adjacent,
and the type \(\C\) intervals bisect the remaining semicircle.
The opposite polar intervals must avoid the interiors of both
type \(\C\) intervals, so they bisect the same semicircle as the
first polar pair. Its midpoint is a vertex of all four polar octants.

\partcase{Case 2: \(b=1\)}
Here \(u=d=1\). By Corollary~\ref{cor:adj} in the north, the
type \(\C\) octants share an equatorial vertex \(m\). Set its
longitude to \(0\). Their intervals are \([-1,0],[0,1]\).
The type \(\U\) range has length \(2\), so it is \([-1,1]\)
and its equatorial vertex is also \(m\).

Let \(t\in[-1,3)\) be the longitude of the type \(\D\) equatorial
vertex. Its range is \([t-1,t+1]\). If \(0<|t|<1\), this vertex
is interior to a type \(\C\) octant. For \(t=\pm1\), a short step
south remains on an edge of a type \(\C\) octant while entering
the type \(\D\) interior, as above. This leaves \(t=0\) or
\(1<t<3\). In the latter case the south polar octant must occupy
a unit interval in \([1,3]\) avoiding \((t-1,t+1)\). The available
lengths on the two sides are
\[
 \max\{t-2,0\},\qquad\max\{2-t,0\},
\]
both less than \(1\). Therefore \(t=0\). The two type \(\C\) octants
and the type \(\U\) and \(\D\) octants share vertex \(m\).

\subsection{Completion of the proof}
In every case four octants have a common vertex \(p'\), so they
tile \(H_{p'}\) by Section~\ref{sec:pole}. If another octant had
a point strictly inside that hemisphere, it would also have interior
points there. Choosing such a point off the finitely many tiling
edges would violate disjointness of interiors. The other three
octants therefore lie in \(H_{-p'}\). Together with
Section~\ref{sec:value}, this proves the Main Theorem.
\hfill\qedsymbol

\section{The three octants in the opposite hemisphere}\label{sec:other}
Fix a tiled hemisphere \(H_{p'}\) as above, put \(q=-p'\), and
denote the remaining octants by \(S_1,S_2,S_3\). By
Lemma~\ref{lem:pole} all three contain \(q\). In fact,
\[
 S_1\cap S_2\cap S_3=\{q\}.
\]
Otherwise the three would contain the entire short arc from \(q\) to
another common point. Take a point of that arc distinct from all
vertices. By \eqref{eq:closure} it must be interior to an edge of
each octant, giving three angles of \(180^\circ\) there. This is
impossible. Lemma~\ref{lem:pole} now shows that \(H_q\) is the
unique closed hemisphere containing these three octants.

\subsection{Classification for a fixed tiled hemisphere}
\begin{prop}
Either all three octants have vertex \(q\), or two have vertex \(q\)
and the third has \(q\) in the relative interior of an edge.
The following descriptions give all packings in the two cases.
\end{prop}
\begin{proof}
If \(q\) is interior to an edge of \(k\) octants, it is a vertex
of the other \(3-k\), by \eqref{eq:closure}. Thus
\[
 (3-k)\,90^\circ+k\,180^\circ\le360^\circ,
\]
so \(k\in\{0,1\}\).

\partcase{Three vertices}
Each octant occupies a longitude interval of \(90^\circ\). In cyclic
order, the gaps \(g_1,g_2,g_3\) between consecutive intervals satisfy
\(g_i\ge0\) and \(g_1+g_2+g_3=90^\circ\). Conversely, any such gaps
and any starting longitude for the first interval give a packing.

\partcase{Two vertices and an edge}
Take \(q=(0,0,-1)\) and denote the coordinate vectors by \(e_x,e_y,e_z\).
The vertex opposite the edge through \(q\) is perpendicular to \(q\),
so we may take it to be \(v_1=-e_y\). At \(q\) the third octant occupies
the entire half-plane of directions with \(y\le0\). The other two
right angles must be adjacent and bisect the complementary half-plane.
The first two octants are therefore
\[
 T(q,e_y,e_x),\qquad T(q,e_y,-e_x).
\]
The remaining vertices \(v_2,v_3\) of the third octant are orthogonal
in the \(xz\)-plane, and \(q\) lies strictly between them on their
short arc. Labeling them so that \(v_2\) has positive first coordinate
gives
\[
 v_2=(\cos\alpha,0,-\sin\alpha),\qquad
 v_3=(-\sin\alpha,0,-\cos\alpha),\qquad 0<\alpha<90^\circ.
\]
Conversely, for each such \(\alpha\),
\(q=\sin\alpha\,v_2+\cos\alpha\,v_3\).
The third octant lies in \(y\le0,\ z\le0\), so its interior misses
the first two. Either construction can be combined with any tiling
of \(H_{p'}\) by four octants.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1,font=\small,thick,line join=round,line cap=round]
\begin{scope}[shift={(-3.35,0)},scale=1.27]
 \fill[cool!14] (0,0)--(1,0) arc[start angle=0,end angle=90,radius=1]--cycle;
 \fill[petrol!19] (0,0)--(0,1) arc[start angle=90,end angle=180,radius=1]--cycle;
 \draw[slate,thin] (0,0) circle (1);
 \draw[cool] (1,0) arc[start angle=0,end angle=180,radius=1]--(1,0);
 \draw[cool] (0,0)--(0,1);
 \filldraw[fill=warm!16,draw=warm] (-.5,0) arc[start angle=180,end angle=270,x radius=.5,y radius=1]
 arc[start angle=270,end angle=360,x radius=.8660254,y radius=1]--cycle;
 \fill[ink] (0,0)circle(1.5pt)node[below,inner sep=4pt]{\(q\)};
 \fill[cool] (0,1)circle(1.35pt)node[above,inner sep=2pt]{\(e_y\)};
 \fill[warm] (0,-1)circle(1.35pt)node[below,inner sep=2pt]{\(v_1\)};
 \fill[warm] (-.5,0)circle(1.35pt)node[above,inner sep=2pt]{\(v_3\)};
 \fill[warm] (.8660254,0)circle(1.35pt)node[above left,inner sep=2pt]{\(v_2\)};
\end{scope}
\begin{scope}[shift={(3,0.97)},scale=1.82]
 \draw[slate,thin] (-1,0) arc[start angle=180,end angle=360,radius=1];
 \draw[slate,thin] (-1.1,0)--(1.15,0)node[right]{\(x\)};
 \draw[slate,dashed,thin] (0,0)--(0,-1);
 \draw[slate,thin] (-30:1)--(0,0)--(-120:1);
 \draw[petrol,thin] (.43,0) arc[start angle=0,end angle=-30,radius=.43];
 \node[petrol] at (-15:.60){\(\alpha\)};
 \draw[warm,very thick] (-120:1)arc[start angle=-120,end angle=-30,radius=1];
 \fill[ink](0,0)circle(1.1pt)node[above,inner sep=2pt]{\(O\)};
 \fill[ink](0,-1)circle(1.5pt)node[below,inner sep=4pt]{\(q\)};
 \fill[warm](-120:1)circle(1.35pt)node[below left,inner sep=1.5pt]{\(v_3\)};
 \fill[warm](-30:1)circle(1.35pt)node[below right,inner sep=1.5pt]{\(v_2\)};
\end{scope}
\end{tikzpicture}
\caption{The second case with \(\alpha=30^\circ\). Left, orthogonal
projection onto the \(xy\)-plane. Right, the semicircular section
in the \(xz\)-plane. The pole \(q\) lies strictly inside the edge
from \(v_2\) to \(v_3\).}\label{fig:tilt}
\end{figure}

\subsection{Changing the tiled hemisphere}
Any four octants tiling a hemisphere contain its pole by
Lemma~\ref{lem:pole}. The angle count forces that pole to be a vertex
of all four. In the second case above the only equatorial vertex
repeated among \(S_1,S_2,S_3\) is \(e_y\). Thus, apart from \(p'\), only \(e_y\)
can be a vertex common to four octants.

If \(e_y\) is an equatorial vertex of the original tiling, exactly
four octants have that vertex. Choosing \(H_{e_y}\) as the tiled
hemisphere leaves two octants from the original tiling and the
tilted octant, all with vertex \(-e_y\). If the original equatorial
vertices avoid \(e_y\), for instance if they are the four vectors
\((\pm e_x\pm e_y)/\sqrt2\) with independent signs, no other tiled
hemisphere is available. In this example the remaining three
octants share the pole but have no common vertex.

\subsection{The octahedral comparison in Conjecture~5.12}\label{sec:reading}
Hass and Schlafly compare the decomposition with an octahedron
with one face removed and then describe a motion about the pole in
that example \cite[Section~5.5, p.~30]{HS}. We interpret the structural
assertion as the hemisphere decomposition in the Main Theorem.
Two further questions arise. Can one always choose the tiled hemisphere
so that the other three octants have a common vertex? Can one move
these three octants continuously to obtain the octahedral example?

\claim{A counterexample to the common-vertex condition}
Take \(\alpha=45^\circ\) in the second case of Section~\ref{sec:other}
and put \(p'=e_z\), \(q=-e_z\). Set
\[
 u=(e_x+e_y)/\sqrt2,\qquad w=(-e_x+e_y)/\sqrt2.
\]
Use the four octants \(T(p',\varepsilon u,\delta w)\) for independent
signs \(\varepsilon,\delta\in\{-1,1\}\). In the opposite hemisphere use
\[
 T(q,e_y,\pm e_x),\qquad
 T\bigl(-e_y,(e_x-e_z)/\sqrt2,(-e_x-e_z)/\sqrt2\bigr).
\]
The first two southern octants lie in \(y\ge0\) and their interiors
have opposite signs of \(x\). The last lies in \(y\le0\) and has \(q\)
as the midpoint of an edge. This packing is optimal. Its only vertex
of multiplicity four is \(p'\). By the preceding subsection, no change
of pole can make the three remaining octants share a vertex. Thus
this stronger condition fails even if the decomposition may be
chosen afresh.

\claim{A deformation to the octahedral example}
Keep the tiled hemisphere fixed. In the second case first decrease
\(\alpha\) continuously to zero. The moving octant stays in
\(y\le0,\ z\le0\) and acquires the vertex \(q\). In either case we now
have three longitude intervals. Fix the start of the first and vary
their cyclic gaps according to
\[
 ((1-r)g_1,\ (1-r)g_2,\ g_3+r(g_1+g_2)),\qquad 0\le r\le1.
\]
The gaps remain nonnegative and their sum is constant. Rotate the
three consecutive intervals together about the polar axis until their
endpoints coincide with the equatorial vertices of the fixed tiling.
This yields the octahedron with one face removed. Each octant moves
rigidly and the interiors stay disjoint throughout. The example above
cannot reach this endpoint by axial rotations alone. Such rotations
preserve the absence of the south pole among the tilted octant's
vertices, whereas every southern face at the endpoint has that vertex.
Section~\ref{sec:clock} gives the precise timing and rotation matrices.

\claim{Corollary on path connectedness}
The space of optimal packings of seven triangles is path connected
modulo simultaneous rotations, permutations of the seven triangles
and independent permutations of the vertices of each triangle.
We use the quotient topology induced by the subspace topology on
the ordered vertex arrays of optimal packings. The
continuous motions above project to paths in the quotient. All endpoints
represent the same point, since rotations of a regular octahedron act
transitively on its faces. Concatenate one projected path with the
reverse of another.

\section{Formal verification of the Main Theorem and Section~8}\label{sec:lean}
\subsection{Formal statement}
The Lean~4 proof is in the \href{https://github.com/WHK1453/seven-spherical-triangles/tree/1366b1cf2c3998a816a3e08e4e5e3629ad97d4d5/Seven-Unified}{\texttt{Seven-Unified} directory}
of the repository specified in Section~\ref{sec:reproduction}.
The root file \texttt{Seven.lean} proves
\texttt{Seven.hass\_schlafly\_5\_12} with no hypotheses.
Its type is \texttt{Seven.MainTheorem}.
Write \(\mathcal A(v,\theta)\) for \texttt{Arrangement}, where \(v\)
is a family of seven ordered triples of unit vectors, and put
\(A=\{\theta:\exists v,\ \mathcal A(v,\theta)\}\). Write
\(\mathcal T(v)\) for \texttt{SphericalTiles}. The statement is
\[
 \sup A=\pi/2\quad\land\quad \pi/2\in A\quad\land\quad
 \forall v\,\bigl(\mathcal A(v,\sup A)\Rightarrow\mathcal T(v)\bigr).
\]
The separate theorem \texttt{Seven.optimal\_attained} states directly
that \(\pi/2\) is the greatest element of \(A\).

\claim{Vertices and angles}
To distinguish an inner product from the pole \(q\) of
Section~\ref{sec:other}, write \(s\) for the inner product of any two
distinct vertices of one triangle. In the small-circle parametrization
of \cite[Section~2]{HS}, the circumradius
\(0<R<\pi/2\) gives
\[
 s=(3\cos^2 R-1)/2,\qquad \det G=(1-s)^2(1+2s)>0,
\]
where \(G\) is the vertex Gram matrix. Thus the linear independence
required by \texttt{Arrangement} is automatic. Conversely, the common
edge length gives the same \(s\) for all seven triangles, and independence
gives \(-1/2<s<1\). For each triple set
\[
 c=\frac{\sum_i v_i}{\norm{\sum_i v_i}},\qquad
 h=c\cdot v_i=\sqrt{(1+2s)/3}.
\]
The unit vectors \((v_i-hc)/\sqrt{1-h^2}\) have pairwise inner product
\(-1/2\). This recovers three equally spaced points on a circle of
spherical radius \(\arccos h\). The tangent vectors \(v_j-sv_i\)
give \(\cos\theta=s/(1+s)\). Even if one admits the limiting hemisphere,
seven such hemispheres cannot have disjoint interiors.

\claim{Interiors and coverage}
For vertices in a common open hemisphere, normalizing nonzero
nonnegative combinations gives the spherical convex hull along short
arcs. In \texttt{Seven/Sphere.lean}, \texttt{triangle\_interior}
identifies the relative interior on the sphere with the strictly
positive combinations on the sphere. Boundary contacts are allowed.

The predicate \texttt{SphericalTiles} selects four distinct indices by
an injection. It asserts pointwise equality of the union with \(H_p\)
and containment of every other triangle in \(H_{-p}\). Any such \(p\)
can be rotated to the north pole. Conversely, at equality each triangle
is an octant. An octant in \(H_p\) meets the equator in at most a
quarter-circle, since only equatorial vertices can occur with positive
coefficient in a point of that intersection. Four octants covering the
equator must therefore each have two equatorial vertices. Their third
vertices all equal \(p\). This accounts for the explicit common vertex
in the formal statement.

\subsection{A parity proof of vertex incidence}
The formal proof of Lemma~\ref{lem:key} uses the same selection as
Section~\ref{sec:key} and replaces Euler's formula by parity. Under the negation of the lemma,
\texttt{grid\_of\_failure} selects three red and three blue octants
such that all nine red--blue pairs meet, none in a special overlap.
Boundary contacts are allowed. Cutting planes, a center for each
octant and a point in each intersection give two-segment paths for
the nine edges of \(K_{3,3}\). Paths for edges without a common
endpoint are disjoint. In particular, two intersections in different
rows and columns cannot both force the same singleton contact.
The separation conditions are open, so the auxiliary drawing can be
put in general position.

Let \(Q\) be an auxiliary vector and write \([abc]\) for the sign
of \(\det(a,b,c)\). For a directed segment \(ab\) and a test point \(x\),
put
\[
 (A,B,C,D)=([Qab],[Qax],[Qbx],[abx]).
\]
When \(A=B\ne C\), assign the pair of bits \((1,0)\) if \(A=D\)
and \((0,1)\) otherwise. In all other cases assign \((0,0)\).
These are the two functions in \texttt{Seven/Link.lean}.
Orient each path from red to blue.
For each path from the red vertex of row \(i\), test both segments
against each of the two blue vertices other than its endpoint.
Summing each bit modulo two over the three paths gives \(T_i,U_i\).
The kernel checks the local identity \texttt{Parity.table} on the
ten determinant signs of five vectors. For two distinct rows sum the
separation identities over the six pairs of paths with distinct blue
endpoints. Terms testing the opposite red endpoint cancel in pairs.
For a single row the bend terms occur twice. The remaining sum is
the parity of the number of equal pairs among the three signs
\([QR_iB_j]\), where \(R_i\) is the red vertex and \(B_j\) runs over
the blue vertices. This number is one or three. These computations give
\[
 i\ne k\ \Longrightarrow\ T_i=U_k,\qquad T_i\ne U_i
\]
in \texttt{GP.rows} and \texttt{GP.oddRow}. Hence
\(T_1=U_2=T_0=U_1\), a contradiction. This proves
\texttt{Seven.no\_grid} without formalizing the embedding and
face count of Section~\ref{sec:key}.

\subsection{The hemisphere decomposition}
The theorem \texttt{Seven.chart\_realization} constructs the longitude
data of Sections~\ref{sec:axis}--\ref{sec:tile} from the octants.
When an octant crosses the equator, its trace can be chosen as
\([0,1]\) in units of a right angle. Otherwise polar octants provide
the reference directions. The construction retains singleton traces.
The strict endpoint inequalities follow from
\texttt{Polar.strict\_endpoints}. The file \texttt{Seven/Labels.lean}
proves that concatenating the sorted lists preserves distinct indices.
Thus the interval argument selects four distinct triangles.
The resulting structure theorem is \texttt{Seven.optimal\_structure}.

\subsection{Classification and rigidity}\label{sec:formal8}
All names in this subsection belong to the namespace \texttt{Seven.Eight}.
The pole argument of \texttt{Full} corresponds to \(p'\) in
Section~\ref{sec:other}, with \(q=-p'\). The predicate requires only
that the four selected triangles have union \(H_{p'}\).
For an optimal packing, \texttt{cap\_iff} recovers their common vertex.
The following assertions therefore apply to every choice of a tiled
hemisphere.

\claim{Uniqueness and classification}
The theorem \texttt{both\_unique} identifies \(q\) both as the unique
point common to the other three octants and as the pole of the unique
closed hemisphere containing them. The theorem
\texttt{complete\_classification} gives the two cases of
Section~\ref{sec:other}.1. In the first, the three nonnegative gaps
sum to a right angle. In the second, \(q\) is interior to an edge
of the third octant and the tilt parameter \(0<s<1\) corresponds
to \(\alpha=s\pi/2\). The theorems \texttt{any\_gaps} and
\texttt{any\_tilt} realize every admissible choice of parameters.
With the four tiles fixed, \texttt{arbitrary\_replacement} shows that
a replacement triple gives a packing if and only if it has one of
the two forms.

\claim{Changing the pole}
The theorem \texttt{Slant.poles} lists all possible poles of a tiled
hemisphere in the tilted case. Theorem \texttt{Slant.rigid\_iff}
gives the criterion in Section~\ref{sec:other}.2. For an injection
\(L\) from four indices to seven, the strengthening \texttt{Strong}
asks whether
\[
 \exists\,p',L\quad \mathrm{Full}(X,p',L)\ \land\ \mathrm{Shared}(X,L),
\]
where the shared vertex of the remaining three triangles may be
any point on the sphere. The construction \texttt{counter\_model}
realizes the \(45^\circ\) example of Section~\ref{sec:reading}.
The theorem \texttt{rigidity\_counterexample} gives an optimal packing
that satisfies the Main Theorem and fails \texttt{Strong}, ruling out
every alternative choice of pole.

\claim{An arbitrary tiling of the northern hemisphere}
The theorem \texttt{north\_alone} starts with four octants with disjoint
interiors whose union is the northern hemisphere. No extension to a
packing of seven is assumed. For any three additional ordered
orthonormal frames, the seven form a packing if and only if the three
satisfy \texttt{Forms}. Together with the parameter realizations above,
this proves the last assertion of Section~\ref{sec:other}.1.

\claim{The precise example and the restrictions on rotation}
The conclusion of \texttt{exact\_counter\_model} fixes the four northern starts \(1/2,3/2,5/2,7/2\) and the southern tilt
\(1/2\), in units of a right angle. By \texttt{no\_reorientation}, if the
original configuration and its image are packings, applying the same
bijection to all vertices preserves the failure of \texttt{Strong}.
In particular, rotating the whole packing cannot remove the obstruction.

By \texttt{deleted\_south}, once four faces of an octahedron with one
face deleted tile the northern hemisphere, each remaining face has
the south pole as a vertex. Thus \texttt{axial\_obstruction} rules out
a deformation by axial rotations alone. Indeed, keep the northern
four fixed and apply any bijection fixing the south pole to the vertices
of the tilted octant. If the resulting configuration is a packing, it
cannot be the octahedral example.

\subsection{The schedule and explicit rotations}\label{sec:clock}
For every optimal packing and every choice of a tiled hemisphere,
\texttt{timed\_motion} supplies a family \(G\) of labelled frames and a
family \(R\) of rotations. The predicate \texttt{Timed} requires the
initial vertices to agree label by label with the given packing. The
four northern frames are fixed, and at every \(t\in[0,1]\) the packing
remains optimal with the same hemisphere decomposition. Both
\texttt{Clock} and \texttt{Rotates} refer to this same \(G\).
Lean represents trajectories by continuous functions on the real line.
Precomposing both the vertex paths and the rotation paths on \([0,1]\)
with \(t\mapsto\min\{1,\max\{0,t\}\}\) extends them constantly beyond
each endpoint without changing the motion on the interval.

\claim{Global and local time}
Choose longitudes so that the northern equatorial vertices have
coordinates \(0,1,2,3\), measured in right angles. The initial
configuration selects one row of the following table in \texttt{Schedule}.
On each closed interval \([a,b]\) use the local parameter
\(r=(t-a)/(b-a)\). The labelled frames agree at the joins.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{lccc}
\hline
Initial state & Remove tilt & Close gaps & Rotate together\\
\hline
Common vertex & Omitted & \([0,1/2]\) & \([1/2,1]\)\\
One tilted octant & \([0,1/2]\) & \([1/2,3/4]\) & \([3/4,1]\)\\
\hline
\end{tabular}
\end{center}
Choose the orientation of the tilt coordinates once. While the tilt decreases to zero as \((1-r)\alpha_0\), the other two
southern frames stay fixed. Choose the cyclic order once for the
remaining motion. At the start of the closing stage, fix a real representative \(s\) of the first longitude and write
\(g_i\ge0\) for the initial gaps, with sum \(1\). During the closing
stage \texttt{OrderedRun} fixes the first start at \(s\) and prescribes
the successive gaps
\[
 (1-r)g_1,\qquad (1-r)g_2,\qquad g_3+r(g_1+g_2).
\]
During the common rotation the starts are \(s+j-rs\), for
\(j=0,1,2\). They finish at \(0,1,2\). At \(t=1\), \texttt{Deleted}
requires a completing eighth octant. All eight use vertices from one
orthonormal basis and its negatives, have pairwise disjoint interiors
and have closed cones covering \(\R^3\).

\claim{Rotations respecting the labels}
Let the columns \(v_{nj}(t)\) of \(A_n(t)\) be the vertices of the
\(n\)-th octant in their original order. The construction
\texttt{rotationPath} gives
\[
 R_n(t)=A_n(t)A_n(0)^{\mathsf T},\qquad
 R_n(t)v_{nj}(0)=v_{nj}(t).
\]
Orthonormality gives \(R_nR_n^{\mathsf T}=I\), so
\((\det R_n)^2=1\). Since \(R_n(0)=I\), a negative determinant
would force a zero by continuity and the intermediate value property.
Thus each \(R_n\) is a continuous path in \(\mathrm{SO}(3)\), represented
by Mathlib's \texttt{Matrix.specialOrthogonalGroup}. The four northern
rotations are identically \(I\).

Here common rotation is measured from the start \(a\) of the last
stage. The three relative matrices \(R_n(t)R_n(a)^{\mathsf T}\) agree
because the longitudes all change by \(-rs\). Indeed the corresponding
axial rotation gives three continuous candidate vertices at mutual
distance \(\sqrt2\), so continuous labels cannot switch between them.
The cumulative rotations need not agree, and no shortest turn is required.

After an initial tilt the last two stages use \(r=4t-2\)
and \(r=4t-3\), respectively. Without a tilt they use \(r=2t\) and
\(r=2t-1\). An arbitrary continuous change of time need not preserve
these equalities for the labelled motion.

\subsection{Synchronization and the quotient space}
We first record three facts about labelled motion.
In the module \texttt{Seven.MotionAudit}, the theorem \texttt{Audit.fixed\_label}
shows that a continuous choice of a vertex of a continuously moving
frame on the unit interval follows one fixed column.
For a given labelled motion, \texttt{Audit.unique\_rotation} gives
uniqueness of the matrices satisfying \texttt{Rotates}.
The theorem \texttt{Audit.exact\_starts} recovers the starting longitudes
from \texttt{OrderedRun}. During gap closure these have representatives
\[
 s,\qquad s+1+(1-r)g_1,\qquad s+2+(1-r)(g_1+g_2).
\]
At the join these agree with the initial values for the final rotation.

\claim{Relative rotations}
Let \(L\) select the four northern octants and set \(a=1/2\) in the
common-vertex case and \(a=3/4\) in the tilted case.
For every continuous labelled motion satisfying \texttt{Clock} and
\texttt{Rotates}, the theorem \texttt{shared\_turn} proves
\[
 R_n(t)R_n(a)^{\mathsf T}=R_m(t)R_m(a)^{\mathsf T}
 \quad(a\le t\le1,\quad n,m\notin\operatorname{im} L).
\]
Indeed, the left side equals \(A_n(t)A_n(a)^{\mathsf T}\).
The three equatorial pairs are \((x,y)\), \((y,-x)\) and \((-x,-y)\) in cyclic order,
up to column permutations. Fixed labels ensure that the relative
maps agree on the polar vector and on both equatorial basis vectors.
The proof of \texttt{synchronized\_iff} adds this identity to
\texttt{Timed} using the very same \(G,R\), yielding \texttt{Synchronized}.

\claim{The quotient topology}
Give the subtype \texttt{Optimal} of optimal vertex arrays its subspace
topology. The space \texttt{Moduli} has the quotient topology.
By \texttt{orbit\_exact}, two arrays represent the same point precisely when
\[
 U X_{nj}=Y_{\sigma(n),\tau_n(j)}\quad\text{for all } n,j
\]
for one \(U\in\mathrm{SO}(3)\), one permutation \(\sigma\) of the seven
triangles and a vertex permutation \(\tau_n\) for each triangle.
To prove \texttt{deleted\_congruent}, complete each endpoint by its
missing octant. Relative to that octant's frame, the eight octants
realize the eight distinct sign triples. When matching the missing
frames, interchange two target columns if necessary to obtain
determinant \(+1\). Matching sign triples now pairs the seven remaining
octants. Thus the paths given by \texttt{to\_deleted} end at the same
quotient point. Reversing one path and concatenating proves
\texttt{moduli\_path\_connected}.

\newpage
\subsection{Reproduction and scope}\label{sec:reproduction}
The \href{https://github.com/WHK1453/seven-spherical-triangles/tree/1366b1cf2c3998a816a3e08e4e5e3629ad97d4d5}{GitHub repository}
contains the Lean~4.29.0 project, with Mathlib v4.29.0 as its only direct
external dependency. To reproduce the recorded checks with Git, elan,
Bash and network access, run
\begin{quote}\small\ttfamily
git clone https://github.com/WHK1453/seven-spherical-triangles.git\\
cd seven-spherical-triangles\\
git checkout 1366b1cf2c3998a816a3e08e4e5e3629ad97d4d5\\
cd Seven-Unified\\
bash run.sh
\end{quote}
The script retrieves the required Mathlib cache and runs
\texttt{lake env bash verify.sh}. This compiles the proof modules in
a temporary directory, audits their axiom dependencies and replays
the project declarations. To inspect the statements and repeat the
audits individually, stay in \texttt{Seven-Unified} and run
\begin{quote}\small\ttfamily
lake build Seven.Unified\\
lake env lean -DwarningAsError=true Check.lean\\
lake env lean -DwarningAsError=true Audit.lean\\
lake env lean -DwarningAsError=true Each.lean\\
lake env lean -DwarningAsError=true ../checks/Reconcile.lean
\end{quote}
The first three Lean files display definitions and statements, audit
the theorems jointly and report their dependencies individually.
The separate \href{https://github.com/WHK1453/seven-spherical-triangles/blob/1366b1cf2c3998a816a3e08e4e5e3629ad97d4d5/checks/Reconcile.lean}{\texttt{Reconcile.lean}}
checks the quotient topology, the orbit relation and the use of a single
motion and rotation family throughout the synchronized construction.
These three checks are outside the counts below.

\claim{Combined theorem}
The module \href{https://github.com/WHK1453/seven-spherical-triangles/blob/1366b1cf2c3998a816a3e08e4e5e3629ad97d4d5/Seven-Unified/Seven/Unified.lean}{\texttt{Seven.Unified}} exports a theorem with no
additional hypotheses. Its name and axiom dependencies can be checked
directly in Lean.
\begin{quote}\small\ttfamily
import Seven.Unified\\
\#check Seven.Eight.unified\_result\\
\#print axioms Seven.Eight.unified\_result
\end{quote}
The first two conjuncts retain the earlier \texttt{full\_result}.
The next five correspond to the supplementary theorems of
Section~\ref{sec:formal8}. Conjuncts eight and nine concern parameters and motion.
The final six encode the results on labels, timing, synchronization
and the quotient. In particular, \texttt{AllSynchronized} applies to every
optimal packing and every choice of tiled hemisphere. The first name below belongs to
\texttt{Seven} and the other project names to \texttt{Seven.Eight}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}ll@{}}
\hline
Conjunct & Content\\
\hline
\texttt{MainTheorem} & Optimal angle and hemisphere decomposition\\
\texttt{SectionEight} & Classification, rigidity and deformation\\
\texttt{IndependentNorth} & Extension of an arbitrary northern tiling\\
\texttt{Reorientation} & Persistence of the counterexample under rotation\\
\texttt{SouthVertex} & Southern vertices at the octahedral endpoint\\
\texttt{AxisLimit} & Obstruction to axial rotations alone\\
\texttt{ExactExample} & Specified northern longitudes and southern tilt\\
\texttt{AllParameters} & Realization of every admissible parameter choice\\
\texttt{AllMotions} & Schedule and rotations of Section~\ref{sec:clock}\\
\texttt{FixedLabels} & Constant column index of a tracked vertex\\
\texttt{UniqueRotations} & Uniqueness for a labelled motion\\
\texttt{ExactStarts} & Starting longitudes in both stages\\
\texttt{EveryTurn} & Relative rotations agree for every admissible run\\
\texttt{AllSynchronized} & Existence of a synchronized motion\\
\texttt{PathConnectedSpace Moduli} & Path connectedness of the quotient\\
\hline
\end{tabular}
\end{center}

\claim{Verification record}
The 81 proof modules comprise 7,566 lines. The project was rebuilt
from an empty build directory using cached, locked dependencies.
A joint audit of all 480 explicitly declared theorems found only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The proofs use no \texttt{sorry}, additional axioms or
\texttt{native\_decide}. LeanChecker replayed all 1,623 project
declarations over the imported dependencies, including 1,124 theorem
declarations counting generated auxiliary theorems. The replay did
not extend to Mathlib itself. The file \href{https://github.com/WHK1453/seven-spherical-triangles/blob/1366b1cf2c3998a816a3e08e4e5e3629ad97d4d5/Seven-Unified/verification.log}{\texttt{verification.log}} records
the checks. The individual record \href{https://github.com/WHK1453/seven-spherical-triangles/blob/1366b1cf2c3998a816a3e08e4e5e3629ad97d4d5/Seven-Unified/each.log}{\texttt{each.log}} combines 453 earlier
entries from unchanged modules with 27 new entries. To check just
the latter, substitute \texttt{NewChecks.lean} for \texttt{Each.lean} above.

The comparison with the original definitions in Section~\ref{sec:lean}.1
remains a mathematical argument in this paper. The formal proof also
uses separation, compactness and density results from Mathlib.

\section*{Disclosure of AI contributions}
The human contributor selected the conjecture, specified methodological
constraints, supplied earlier material and review comments, and directed
the investigation, including repeated reviews and formal verification.
The contributor claims neither independent discovery of the proofs nor
complete personal verification of the manuscript.

The mathematical arguments, manuscript, figures and Lean code were
generated by AI. Model names follow the contributor's account.
An earlier solution by Anthropic's Claude Opus 5.6 to a related problem
on obtuse trihedral angles supplied the ideas of inscribed octants,
antipodal images, exceptional overlaps and planar graph bounds.
OpenAI's GPT-6.3 Astra developed the vertex incidence argument and the
longitude analysis, drafted the Chinese manuscript, prepared the figures
and wrote the English version. Separate AI reviews prompted revisions to
the singleton case of Lemma~\ref{lem:int}, the graph construction and the
strict inequalities in Lemma~\ref{lem:strict}.

Google's Gemini 4 Neon suggested the two cases and tilted example in
Section~\ref{sec:other}. Claude Opus 5.6 suggested the shorter argument in
Section~3 and the path connectedness corollary. GPT-6.3 Astra developed
the proofs, the change-of-pole criterion and the deformation argument.
It also devised the determinant-sign parity argument, formalized the
results, and ran the checks and replay described in
Section~\ref{sec:reproduction}. Separate AI agents compared the Lean
statements with the conjecture and the manuscript, including the
classification, motion, rotations and quotient. AI assistance also
covered preparation of this pdf\LaTeX{} edition.

Lean verifies the formal statements. Whether they capture the intended
geometric assertions remains a question for mathematical review.
The AI reviews do not constitute independent human peer review.

\end{document}